\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs}
\usepackage[margin=0.97in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{
  pdftitle={Three-torsion in the Tate--Shafarevich groups of quadratic twists of BSD twins},
  pdfauthor={Meng Tong},
  pdfsubject={Number theory (MSC 2020: 11G05)},
  pdfkeywords={elliptic curves, quadratic twists, BSD twins, visibility}
}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newcommand{\leanref}[1]{\nobreak\hspace{.20em}%
  \ifcsname shownlean#1\endcsname\else
    \expandafter\gdef\csname shownlean#1\endcsname{1}%
    \hypertarget{claim.#1}{}%
  \fi\hyperlink{lean.#1}{\textsf{\footnotesize[Lean #1]}}}
\newcommand{\code}[1]{{\ttfamily\detokenize{#1}}}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\Sha}{\mathop{\mathrm{Sha}}\nolimits}
\newcommand{\Sel}{\operatorname{Sel}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\numberwithin{equation}{section}

\newcommand{\paper}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Three-torsion on twists of BSD twins]{Three-torsion in the Tate--Shafarevich groups of quadratic twists of BSD twins}
\author{Meng Tong}
\date{December 13, 2026}
\subjclass[2020]{11G05, 11G40, 11N36}
\keywords{Elliptic curves, quadratic twists, Tate--Shafarevich groups, visibility, prime values}
\newcommand{\leanlink}{\href{https://github.com/Tom-MengTong/lean-math-papers/tree/94f7a47d54f984d23cf739fd128129158dd7c061/papers/visibility-bsd-twins}{Lean companion (commit \texttt{94f7a47d})}}
\begin{document}
\begin{abstract}
We give an unconditional quantitative version of the existence conclusion
of Shiga's Theorem 6.2 for the same pair of elliptic curves,
38025.ck1 and 38025.ck2. For at least a constant times
$\sqrt{Y}/(\log Y)^3$ positive squarefree parameters up to $Y$,
each a product of three distinct primes, the simultaneous twists
have identical BSD data, minimal discriminants and Kodaira symbols.
Each has exactly two rational points, no rational three-isogeny and
two independent elements of order three in its Tate--Shafarevich group.
We combine an explicit descent at a split norm prime with a two-coordinate
prime count using the methods of Green--Sawhney and Achenjang--Woo.
The prime-value problem for Shiga's cubic remains open.
A Lean companion verifies the rational point counts for every admissible input.
\end{abstract}
\maketitle
\section{Introduction}
Can a fixed elliptic curve over $\Q$ with irreducible three-torsion have
infinitely many quadratic twists with nonzero three-torsion in its
Tate--Shafarevich group? Shiga highlights this question in
\cite[p.~3]{Shiga}. For curves with a rational cyclic nine-isogeny,
Bhargava, Klagsbrun, Lemke Oliver and Shnidman
\cite[Theorem~1.2]{BKLOS} obtain a positive proportion result for at least
one curve in the isogeny. In the irreducible case there is no rational
three-isogeny with which to make that comparison.

We answer the infinitude question for both members of a pair studied
by Shiga \cite{Twins,Shiga}. In addition we keep the two curves
indistinguishable by the data in the Birch and Swinnerton-Dyer formula.

Write \(C(a,b):y^2=x(x^2+ax+b)\), \(C(a,b)^D=C(aD,bD^2)\), and put
\[
 a=25350,\quad b=2471625=195^2\cdot65,\quad c=a^2-4b=3120^2\cdot65,
 \quad E=C(a,b),\quad E'=C(-2a,c). \tag{1}
\]
These are the two-isogenous curves 38025.ck1 and 38025.ck2. Write \(\mathrm{Sha}\) for the Tate–Shafarevich group. For a curve over \(\mathbf Q\) use the six data
\[
 \left(L(s),\ C(\mathbf Q),\ \operatorname{Reg},\ \Omega,\ (c_l)_l,\ \mathrm{Sha}\right).
\]
Here the real period integrates the absolute value of a minimal differential over the whole real locus. Equality of groups means abstract isomorphism.

\begin{thm} For all sufficiently large \(Y\), there are at least
\[
                 c_0\sqrt{Y}/(\log Y)^3                    \tag{2}
\]
distinct positive squarefree integers \(D\le Y\), each with exactly three prime factors, for which the following hold. Here \(c_0>0\) is absolute.
\begin{enumerate}

\item Both twists have exactly two rational points and hence rank zero. Their six BSD data, Kodaira symbols at all finite places and signed minimal discriminants agree. Their \(j\)-invariants are \(257^3\) and \(17^3\).
\item Neither has a rational three-isogeny. Their common Tate–Shafarevich group has trivial two-primary part and contains \((\mathbf Z/3)^2\).

\end{enumerate}
\end{thm}
The construction proves the existence conclusion of \cite[Theorem 6.2]{Shiga} in the same twist family, using a theorem on prime values in two variables in place of a conjecture on prime values of one cubic. It gives no information about the prime values of that cubic, nor about positive density, finiteness of the odd-primary parts, or the BSD leading coefficient. A distinct \(D\) changes the common minimal discriminant.

Shiga \cite[Example 3.3(2) and Theorem 5.4]{Shiga} already uses the
auxiliary curve obtained here from the Hessian, including for the
twist by 17. The conditional infinitude argument in Theorem 6.2
uses 38025.i1. Here we produce twists by products of three
distinct primes using the former auxiliary curve. The issue is that its norm prime \emph{splits} in the common two-division field. Proposition 6.3 of Shiga's earlier paper~\cite{Twins} only treats inert factors. In Section~3 we calculate the relevant quartic character by explicit
periods. Sections~4--6 compare the BSD data and transfer three-Selmer
classes from the auxiliary curve. Section~7 counts the parameters.
The use of a norm prime together with descent is inspired by
\cite[Sections 10--13]{AW}. Appendix~\ref{app:ellipse} supplies a proof of
the prime-values input in the precise case needed here, using
Green--Sawhney \cite{GS} directly. We use neither Theorem A nor
Lemma 7.3 of \cite{AW} as an input.

\smallskip
\noindent\textit{Verification guide.}
The \leanlink{} is public. Numbered Lean references link to a declaration index at the end.
The rational point assertion for any input satisfying (4) is machine checked. The analytic count and the
cohomological inputs to the three-torsion assertion remain paper proofs.

\section{The prime conditions}

Put
\[
 A=-199290,\quad B=9930136905=9\cdot65\cdot257^3,\quad
 F=C(A,B),\qquad 4B-A^2=4043520=2^8 3^5\cdot65. \tag{3}
\]
Use signed primes \(U,V\) satisfying
\[
 (U,V)\equiv(19,11)\pmod{400920},\qquad UV>0,\quad
 q=U^2+4AUV+16BV^2\ \text{prime},\qquad D=UVq.              \tag{4}
\]
Here \(400920=8\cdot3\cdot5\cdot13\cdot257\). The primes \(|U|,|V|,q\) are automatically distinct. Indeed \(u=|U|\)
has residue \(19\) or \(5\bmod24\), \(v=|V|\) has residue \(11\) or
\(13\), and \(q\) has residue 1. None divides the modulus. Direct reduction gives
\[
 \begin{gathered}
 q\equiv1\bmod24,\qquad D\equiv17\bmod24,\qquad
 q\equiv U^2\bmod65,\qquad D\equiv (19\cdot33)^2\bmod257,\\
 (65/u)=(65/v)=-1,\qquad (257/u)=-1.
 \end{gathered}\tag{5}
\]
In this display and below \((\cdot/l)\) denotes the Legendre symbol at an odd prime \(l\), with the Jacobi convention for composite moduli. For the congruence at 257, the product is \(U^2 V(U+4AV)\) and \(11(19+4A\cdot11)\equiv33^2\). The congruence modulo 24 follows by reducing \(q\) modulo 8 and 3. The signs of \(U,V\) do not affect the quadratic characters of 5, 13 and 257. In particular \(q\) splits in the two-division field and
\[
 (UV/q)=(q/u)(q/v)=(16Bv^2/u)(u^2/v)=(65/u)(257/u)=1.       \tag{6}
\]
This uses \(q\equiv1\bmod4\). No symbol between \(u\) and \(v\) occurs \leanref{1}.

\section{A single split prime in the two-descent}

\subsection{The quartic character} For either choice of \(\sqrt{65}\) modulo \(q\), set
\(\gamma=a+390\sqrt{65}\). Then
\[
                          (\gamma/q)=-1.                     \tag{7}
\]
One explanation for the sign is that
\(\Q(\sqrt{65},\sqrt\gamma)\) is cyclic quartic. The norm of
\(\gamma\) is \(3120^2\cdot65\), a nonsquare in \(\Q\).
The lift of conjugation taking \(\sqrt\gamma\) to
\(3120\sqrt{65}/\sqrt\gamma\) has square acting by negation on
\(\sqrt\gamma\). We compute the sign directly in the residue field.

Take primitive fifth and thirteenth roots of unity \(z,t\), respectively,
in \(\overline{\F}_q\). Put
\[
 \begin{aligned}
 x&=1+2(z+z^4), & b_0&=z-z^4,\\
 y&=1+2(t+t^3+t^4+t^9+t^{10}+t^{12}),&
 c_0&=t+t^3+t^9-t^4-t^{10}-t^{12}.
 \end{aligned}
\]
Expanding and using the two cyclotomic equations gives
\(x^2=5,\ 2b_0^2=-(5+x),\ y^2=13,\ 2c_0^2=3y-13\).
Since \(q\equiv1\bmod5\) and \(q\equiv10\bmod13\), Frobenius
fixes \(x,b_0,y\) and negates \(c_0\). For \(S=xy\) we have
\[
 S^2=65,\qquad (b_0c_0(4-x+y))^2=2(65-S).
\]
Choose \(w\in\F_q\) with \(w^2=3\), using \(q\equiv1\bmod24\).
Then \(wSb_0c_0(4-x+y)\) is a square root of \(a-390S\)
negated by Frobenius. It is nonzero since
\((a-390S)(a+390S)=(3120S)^2\ne0\). Thus both signs yield
nonsquares, proving (7). In particular \(UV\gamma\) is a nonsquare
by (6) \leanref{2}.

\subsection{Local conditions} Let \(\phi:E^D\to E'^D\) be the quotient by \((0,0)\), with dual \(\widehat\phi\). In the standard two-isogeny descent \cite[Chapter X]{Sil}, \(W_l=E'^D(\mathbf Q_l)/\phi E^D(\mathbf Q_l)\) maps to square classes by \(x\), with \((0,0)\) mapping to \(cD^2\sim65\) and the identity to 1. At every odd prime,
\[
 |W_l|=2\, c_l(E'^D)/c_l(E^D)=2.                         \tag{8}
\]
Indeed, at 3 both have type \(I_0^*\) and Tamagawa number 2. They are locally ramified twists of good curves whose reduced cubics have one rational root (the remaining discriminant has class \(65\), nonsquare at 3). At 5 and 13 both have type \(III^*\) and Tamagawa number 2, by the valuations of the discriminant and \(c_4\), or by Tate's algorithm. At a prime dividing \(D\) both have type \(I_0^*\), with Tamagawa number 2 at \(u,v\) and 4 at \(q\) by the same reduced cubic test. All other odd primes give good reduction. For the local index formula, give each group the Haar measure
of a minimal differential. The index of the image equals the
kernel size times the target-to-source volume ratio divided by the
absolute pullback factor, by change of variables on small open subgroups.
The volume is \(c_l\) times the number of nonsingular residue points
divided by \(l\), since the formal subgroup has volume \(1/l\).
The residue counts agree by isogeny at good places and equal \(l\)
at additive places. The odd local ratio uses that the degree is 2, so the pullback on minimal differentials has unit coefficient there.

The real Kummer image is trivial in square classes since the three roots on the target are nonnegative. At 2 the image consists of all unit classes. We give the details. For \(D=1\) the changes from good integral models have \(x=4x'-8451,\ y=8y'+4x'\) for \(E\) and \(x=16x'+16896,\ y=64y'+32x'\) for \(E'\). Direct substitution gives integral coefficients and odd discriminants. For the displayed nonminimal models the isogeny pulls back \(dx/(2y)\) up to sign to itself, as follows by differentiating \(x'=x+aD+bD^2/x\). Thus on minimal models the pullback factor at 2 is 2 up to a unit. The local index formula gives \(|W_2|=4\). These sizes persist since \(D\) is a 2-adic square. To see directly that all image valuations are even, take a nonzero target coordinate \(x\) with odd valuation \(t\). For \(t<2\) or \(t>6\), the lowest term in \(x(x^2-2aDx+cD^2)\) has odd valuation. For \(t=3,5\), divide by \(4x^2\). The resulting unit
\[
                x/4-12675D+cD^2/(4x)
\]
is \(3\) or \(7\bmod8\), again impossible. This proves the assertion. For the local isogeny index and the good changes one can also compare Shiga, Lemma 6.1 and Remark 6.2~\cite{Twins}.

At good primes away from 2 the image is unramified. At \(3,5,13,u,v\) it is generated by 65 because this class is nontrivial there. A global Selmer representative must therefore be of the form
\[
 d=5^i13^j q^k,\qquad i,j,k\in\{0,1\}.
\]
At 5, divide by \(65^i\). The unit must be square, \(q\) is a square and 13 is a nonsquare, so \(i=j\). At \(q\), the target has a point of order two with \(x=D\gamma\), using a lift of the square root to \(\mathbf Q_q\). This has valuation 1 and generates \(W_q\). The class \(q\) would be admitted exactly if \((UV\gamma/q)=1\), contradicted by (6) and (7). Thus \(k=0\).

The two isogeny Selmer groups therefore satisfy
\[
 \operatorname{Sel}_{\phi}(E^D)=\langle65\rangle,\qquad
 |\operatorname{Sel}_{\widehat\phi}(E'^D)|=2.               \tag{9}
\]
The second equality follows from the Cassels isogeny formula \cite{Cassels}. Both rational kernels have size 2, the odd local ratios are 1, and the factors \(1/2\) at infinity and \(2\) at 2 cancel. In the exact sequence for the two successive isogenies, the initial subgroup \(E'^D[\widehat\phi](\mathbf Q)/\phi E^D[2](\mathbf Q)\) already has order 2. Thus the two-Selmer group of \(E^D\) has order at most 2, and likewise with the curves exchanged. Rational two-torsion gives equality. Both ranks are zero and both two-primary Tate–Shafarevich groups vanish.

For comparison with the code, the homogeneous equation for the
square class \(d\) on \(C(a_1,b_1)\) is
\[
 d w^2=d^2m^4+a_1dm^2n^2+b_1n^4,\qquad (m,n)\ne(0,0).
\]
The cases \(n=0\) and \(m=0\) account for the identity and \((0,0)\),
respectively. For each of the two twists the Lean companion proves
directly that a squarefree integer \(d\) is represented over \(\mathbf R\)
and every \(\Q_l\) exactly when \(d=1\) or \(65\) \leanref{3}.
This checks the local image calculations in (9) by a separate route.
The identification with Selmer groups and the exact sequences are
classical inputs.

\section{Comparison of the two curves}

Each rational two-primary torsion subgroup has order two. Indeed on each curve there is only one nonzero rational point of order two, and it cannot be twice a rational point since its Kummer class for the incoming isogeny is 65. In fact both groups of rational points have order two \leanref{4}.
For \(E\) the integral model at 2 just given reduces to
\(Y^2+XY=X^3+X^2+1\) over \(\F_2\), and for \(E'\) to
\(Y^2+XY=X^3+X^2+X\). Each has exactly two points, including
the origin. Since the twists are locally unchanged, injectivity of
prime-to-two torsion under good reduction excludes all odd torsion.

The isogenies identify the odd-primary parts of the two
Tate--Shafarevich groups since both composites act by 2. These groups
are torsion by restriction and corestriction for a splitting field
of each torsor. This argument does not assume their finiteness.

The common signed minimal discriminant, from the changes at 2 and the odd minimal equations, is
\[
                         3^6 5^9 13^9 D^6 .                 \tag{10}
\]
The Kodaira symbols and Tamagawa numbers were computed above. The isogeny preserves the \(L\)-function. Regulators in rank zero are 1. For the periods, the absolute pullback factor between global minimal differentials is 2 by the finite-place computations. The real map is onto by the real Kummer calculation and has kernel of size 2. Integrating gives equality of the periods. This verifies the six data directly, or one may compare Shiga, Proposition 5.3~\cite{Twins}.

\section{The auxiliary curve}

The Hessian of \(x^3+ax^2z+bxz^2-y^2z=0\) is, up to a constant,
\[
 (3x+az)y^2=z\{(a^2-3b)x^2+abxz+b^2z^2\}.
\]
Put \(X=z,\ Z=3x+az,\ J=a^2-3b\). Multiplication by 9 gives
\[
 (3y)^2Z=X\{J^2X^2+(-2a^3+9ab)XZ+JZ^2\}.
\]
Multiply the \(X\) and \(3y\) coordinates by \(J^2\) and scale the resulting Weierstrass coordinates down by the square and cube of \(195\cdot65\). This gives precisely (3), a smooth cubic, with the same origin \((0:1:0)\). Translating the abscissa of \(E\) by \(x=X-a/3\) gives
\(y^2=X^3-211735875X+1185817018750\).
Starting from this equation, the short Weierstrass coefficients of Shiga's \(F_{1728/16972865}\) are those of the short model of \(F\) multiplied by the fourth and sixth powers of \(257/511\), respectively, by substitution in Shiga, Theorem 3.1~\cite{Shiga}.

For a smooth plane cubic in characteristic zero its flexes are its intersections with its Hessian. In the pencil generated by the cubic and its smooth Hessian, the nine base points are flexes of every smooth member. To recall why, put the cubic over the algebraic closure in Hesse form \(x^3+y^3+z^3-3txyz=0\). The Hessian is another member of the same pencil by taking the determinant, and the nine points \(xyz=x^3+y^3+z^3=0\) are its flexes as well. Equivalently use the classical Hesse pencil theorem. With origin a common flex, the common points are exactly the points of order dividing three on each curve. Opposites are determined by lines through the origin, sums on nonvertical triples by the third intersection, and doubling by negation. Thus identifying the points preserves the group law and is Galois equivariant. Quadratic twisting both modules gives
\[
                    E^D[3]\simeq F^D[3].                    \tag{11}
\]
Explicitly, the map in (11) fixes the origin and on the other
three-torsion points is
\[
   (x,y)\longmapsto
    \left(\frac{2511513225 D^2}{3x+25350D},
           \frac{594441 D y}{3x+25350D}\right).
\]
These are the preceding coordinate changes after twisting.
The denominator is nonzero on this locus, as one sees by evaluating
the three-division polynomial at its zero. The companion verifies
additivity, bijectivity and equivariance directly \leanref{5}. At 7 the original \(E\) reduces to \(y^2=x(x+1)(x+2)\), of trace zero by reflection about \(-1\). Frobenius has irreducible polynomial \(T^2+1\bmod3\). Twisting by a character preserves irreducibility and the two-isogeny is an isomorphism on three-torsion. In particular none of the three twists admits a rational three-isogeny.
Equivalently one can rule out a stable line by testing the homogeneous
three-division polynomials at 7 after scaling \(x\) by \(D\)
\leanref{6}.

The auxiliary curve has an explicit point. In the equation \(D y^2=x(x^2+Ax+B)\), use
\[
                 (x,y)=\left(U/(4V),1/(8V^2)\right).           \tag{12}
\]
In the model \(F^D\) the coordinates are \((Dx,D^2y)\). The first has square class \(q\). The unique nontrivial rational point of order two has Kummer class \(B\sim65\cdot257\), so it is not divisible by two. Every odd-order point is divisible by two. Since \(q\) is neither trivial nor the two-torsion class, (12) has infinite order, with no exceptional specializations needed \leanref{7}.

\section{Local comparison at three and parity}

At 2 the curve \(F\) has good reduction, from \(x=4x'+66429,\ y=8y'+4x'\). At 5 and 13 it has type \(III\). At 3 the valuations of \(c_4,\Delta,j\) are \(2,9,-3\), giving potentially multiplicative additive reduction of type \(I_3^*\) (the splitting character has conductor exponent 1 at the odd prime 3). Indeed \(-c_6(F)/27\equiv2\bmod3\), so
\(-c_6(F^D)=-D^3c_6(F)\) has square class 3 over \(\Q_3\).
Twisting once more by 3 and scaling by \(3^2,3^3\) gives
unit \(c_4\), discriminant valuation 3 and square \(-c_6\),
hence split multiplicative reduction. The ramified quadratic twist
has conductor exponent 2 by the tame inertia action without fixed
vectors. Ogg's formula gives \(9+1-2=8\) geometric components,
as required for \(I_3^*\).
At 257 the reduced nodal tangent cone has slopes \(\pm\sqrt A\), with \(A\equiv142\) a nonsquare. This is nonsplit \(I_6\). Frobenius acts by negation on the
geometric component group \(\mathbf Z/6\), so its rational subgroup
has order 2. These are all its bad places by (3). The twist is locally unchanged at 257 by (5). At each prime dividing \(D\) the auxiliary type is \(I_0^*\), and at 3, 5 and 13 unramified twisting preserves the given types. Thus all finite Tamagawa numbers of \(F^D\) and of \(E^D\) are prime to 3.

Both global root numbers are \(+1\). Here are the signs using the local root number formulas of \cite{Rohrlich}. At 3, \(E^D\) is a ramified quadratic twist of a good curve and \(F^D\) a ramified quadratic twist of a split multiplicative curve. In each case the two unramified constituents of the underlying
Weil representation are twisted by the ramified quadratic character.
Their unramified phases cancel by the determinant, leaving the
square of the normalized quadratic Gauss sum. The monodromy
correction is trivial since inertia has no invariants.
Both signs are \((-1/3)=-1\). At 5 and 13 the types \(III\) and \(III^*\) have the same sign \((-2/l)=-1\). At 257 the sign is positive in both cases. The new signs at \(l\mid D\) multiply to \((-1/D)=1\). The infinite sign is \(-1\).

For completeness, \(E^D(\mathbf Q_3)[3]=0\). Indeed the division polynomial
\[
                  3x^4+4aDx^3+6bD^2x^2-b^2D^4
\]
can only have a root of valuation 0 or 1, by the lowest terms. In the unit case division by 3 gives \(x\equiv D\bmod3\). Then \(y^2\equiv D\equiv-1\bmod3\). In the other case write \(x=3z\), \(a=3a_0,\ b=9b_0\), with \(a_0,b_0\equiv2\bmod3\). Division by \(3^4\) gives \(4a_0Dz^3\equiv b_0^2D^4\), or \(z\equiv2D\bmod3\). Then \(z(z^2+a_0Dz+b_0D^2)\) is a unit, forcing \(v_3(y^2)=3\). Both cases are impossible. The same vanishing for \(F^D\) follows from (11) \leanref{8}.

At each \(l\ne3\) the two local Kummer images for three-torsion coincide under (11). Indeed, when the rational component group has order prime to 3, every class can be represented on the identity component. Such representatives become divisible by 3 over the maximal unramified extension, by divisibility on the connected geometric special fibre and Hensel lifting. Thus the image lies in unramified cohomology. Their orders agree since
\[
 |C(\mathbf Q_l)/3C(\mathbf Q_l)|=|C(\mathbf Q_l)[3]|
 =|H^1_{\rm ur}(\mathbf Q_l,C[3])|
\]
for \(C=E^D,F^D\). The first equality uses that multiplication by 3 is invertible on an open pro-\(l\) subgroup. The last uses Frobenius coinvariants on inertia invariants. Real cohomology here vanishes. At 3 the common local torsion is zero and \(F^D(\mathbf Q_3)/3\) has dimension 1 by the open subgroup isomorphic to \(\mathbf Z_3\). Hence the kernel of localization at 3 in \(\operatorname{Sel}_3(F^D)\) is inside \(\operatorname{Sel}_3(E^D)\), giving
\[
          \dim\operatorname{Sel}_3(E^D)
            \ge \dim\operatorname{Sel}_3(F^D)-1.              \tag{13}
\]

By Dokchitser–Dokchitser, Theorem 1.4~\cite{DD}, both three-power Selmer coranks are even. For either curve \(C\), write \(B_3=\Sha(C)[3^\infty]\),
\(B_{\rm div}\simeq(\Q_3/\mathbf Z_3)^d\) for its maximal divisible
subgroup and \(H=B_3/B_{\rm div}\), finite by Selmer cofiniteness.
Divisibility gives the exact sequence
\[
 0\longrightarrow B_{\rm div}[3]\longrightarrow B_3[3]
 \longrightarrow H[3]\longrightarrow0 .
\]
The Cassels--Tate pairing modulo divisible subgroups
\cite{Tate,PS} is perfect and alternating on \(H\), so its elementary
divisors come in pairs. Since \(C(\Q)[3]=0\), the Kummer sequence gives
\[
 \dim_{\F_3}\Sel_3(C)=\operatorname{rank} C(\Q)+d+\dim_{\F_3}H[3]
 \equiv\operatorname{corank}_{\mathbf Z_3}\Sel_{3^\infty}(C)\pmod2 .
\]
In particular the nonzero Mordell–Weil rank of \(F^D\) implies three-Selmer dimension at least 2. By (13) and parity, \(E^D\) also has three-Selmer dimension at least 2. Its rank is zero by (9), so the entire group maps isomorphically to \(\mathrm{Sha}(E^D)[3]\). The same conclusion follows for \(E'^D\) by the two-isogeny.

This proves the assertion for every input (4). The dimension argument
and the final injection are checked conditionally in Lean \leanref{9}.
In particular the parity of the two dimensions is an explicit
hypothesis there.

\section{Counting the twists}
Put \(M=400920\), \(U=19+Mx\), \(V=11+My\) and
\[
 Q=U^2+4AUV+16BV^2=(U+2AV)^2+195(288V)^2.\tag{14}
\]
Write \(\rho X\) for the area of the ellipse \(Q\le X\) in the
\((x,y)\)-plane, so \(\rho=2\pi/(576M^2\sqrt{195})\).

\begin{lem}
There are \(\gg X/(\log X)^3\) integer pairs in this ellipse with
\(U,V\) signed primes, \(UV>0\), and \(Q\) prime.
\end{lem}
\begin{proof}
\textit{The full ellipse.}
To compare with \cite[Theorem A]{AW}, make the unimodular change
\(h=x+2Ay\), keeping \(y\) fixed. Take \(\alpha=\sqrt{-195}\) and
\[
\begin{aligned}
 T_1(h)&=19+22A+Mh, & T_2(y)&=288(11+My),\\
 L_1(h,y)&=19+M(h-2Ay), & L_2(h,y)&=11+My .
\end{aligned}
\]
Then \(N(T_1+T_2\alpha)=Q\) and the linear parts of \(L_1,L_2\)
have determinant \(M^2\). The change is bijective modulo every integer.
The index of \(\mathbf Z[\alpha]\) in the maximal order is two,
so the area factor in that theorem is precisely \(\rho\).
This choice also puts the lattice in the coordinates used in
\cite[Sections 5 and 7]{AW}. Indeed \(195\cdot288M^2\mathcal O_K\)
is contained in \(M\mathbf Z+288M\alpha\mathbf Z\), where here
\(K=\mathbf Q(\sqrt{-195})\). Of two generators differing by the
unit \(-1\), at most one satisfies \(U\equiv19\bmod M\).
We use \(\Lambda(n)=\Lambda(|n|)\) for \(n\ne0\) as in \cite[Definition 3.1]{AW}. Write
\[
 g(l)=l^{-2}\#\{(x,y)\bmod l:\ l\mid UVQ\},\qquad
 \mathfrak S=\prod_l(1-g(l))(1-1/l)^{-3}.
\]
For \(l\mid M\), \(g(l)=0\) by (5). Otherwise the bad set is the two axes and \(1+\xi(l)\) further lines in \((U,V)\), with \(\xi\) the quadratic character of discriminant \(-195\). In fact \(4B-A^2=144^2\cdot195\). All the lines are distinct since primes dividing \(2B(4B-A^2)\) divide \(M\). Thus \leanref{10}
\[
             g(l)=\frac{3+\xi(l)}{l}-\frac{2+\xi(l)}{l^2}
                   \quad (l\nmid M).                              \tag{15}
\]
In particular \(g(l)<1\), including \(l=7\). The local factor is \(1-\xi(l)/l+O(l^{-2})\) off this fixed set. The product in prime order converges to a positive number by the prime number theorem for fixed progressions. The full-ellipse estimate proved in Appendix~\ref{app:ellipse} is
\[
 \sum_{Q\le X}\Lambda(U)\Lambda(V)\mathbf{1}_{\mathbb P}(Q)
                  \sim\mathfrak S\rho X/\log X.                       \tag{16}
\]
This is the only prime-values result in two variables used below.

\textit{The sign condition.}

In (16) either linear variable has absolute value \(O(\sqrt X)\) with a fixed, possibly large, constant. The terms where one is a proper prime power contribute \(O(X^{3/4}\log^3 X)\). For fixed \(0<\theta<1/4\) and \(z=X^\theta\), the terms with any prime factor in the three prime slots at most \(z\) after removing powers contribute \(O((z\sqrt X+z)\log^2 X)\), using the smaller ellipse for the third slot. Both costs are negligible.

Let \(\mathcal R_X\) denote the part with \(UV<0\). In the coordinates
\[
                  s=U+2AV,\qquad t=2\sqrt{4B-A^2}\,V
\]
the ellipse is a disk. Since \(A<0\), the unwanted sectors have combined area fraction
\[
     \delta=\frac1\pi\arctan\left(\frac{\sqrt{4B-A^2}}{|A|}\right)
             < \frac1{250}.                                        \tag{17}
\]
Indeed for \(t>0\) we need \(s<-|A|t/\sqrt{4B-A^2}\), and the opposite sector contributes equally. One can use \(\sqrt{4043520}<2011\) and \(\pi>3\). The linear change has constant Jacobian.

We detail the upper sieve in order to retain its constant. Let \(P\) be the product of primes at most \(z\) with \(g(l)>0\). Extend \(g\) multiplicatively to squarefree integers and put \(h(l)=g(l)/(1-g(l))\), also extended multiplicatively. For \(d\mid P\) the number of integer points of \(\mathcal R_X\) with \(d\mid UVQ\) is
\[
          \delta\rho X g(d)+O(4^{\omega(d)}(\sqrt X+d)).           \tag{18}
\]
There are \(d^2g(d)\le4^{\omega(d)}d\) residue classes by CRT. In each, the lattice error is \(O(\sqrt X/d+1)\) by the boundary length of the two sectors.

Write \(G(z)=\sum_{d\le z,\,d\mid P}h(d)\). Selberg's square gives the upper bound
\[
 \#\{(x,y)\in\mathcal R_X\cap\mathbf Z^2:(UVQ,P)=1\}
 \le \delta\rho X/G(z)+ o(X/(\log X)^3).                       \tag{19}
\]
Indeed take \(\lambda_d\) supported on \(d\mid P,\ d\le z\), defined by
\(\sum_{\substack{d\mid P,\ d\le z\\ r\mid d}}\lambda_dg(d)=\mu(r)h(r)/G(z)\) for each \(r\mid P,\ r\le z\), where the sum is over the allowed multiples \(d\) of \(r\). Möbius inversion gives \(\lambda_1=1\) and
\[
 |\lambda_d|=\frac{h(d)}{g(d)G(z)}
 \sum_{\substack{a\le z/d\\a\mid P,\ (a,d)=1}}h(a)
 \le\prod_{l\mid d}(1-g(l))^{-1}=X^{o(1)}.
\]
On expanding the weight \((\sum_{d\mid UVQ}\lambda_d)^2\), the main quadratic form is \(1/G(z)\), since
\[
 g([d,e])=g(d)g(e)\sum_{r\mid(d,e)}1/h(r).
\]
With this divisor identity and the weight equations as inputs,
the finite diagonalization and upper bound are checked in Lean \leanref{11}.
There are at most \(z^2\) pairs of divisors, each with least common
multiple at most \(z^2\). The errors in (18) sum to at most
\[
 X^{o(1)} z^2(\sqrt X+z^2)=o(X/(\log X)^3),
\]
where the implied rate can depend on the fixed choice of \(\theta\).

For clarity the asymptotic of the denominator is
\[
                         G(z)\sim\frac{(\log z)^3}{6\mathfrak S}.    \tag{20}
\]
The series \(\prod_l(1+h(l)l^{-s})\) for real \(s>0\) factors as \(\zeta(1+s)^3 L(1+s,\xi)\) times a product absolutely convergent down to \(s=0\), by (15). Its leading constant after multiplying by \(s^3\) is \(\prod_l(1+h(l))(1-1/l)^3=1/\mathfrak S\), since the Dirichlet Euler product converges in prime order. Apply the Hardy–Littlewood–Karamata Tauberian theorem \cite[Theorem 1.7.1]{BGT} to the positive measure with mass \(h(d)\) at \(\log d\) for squarefree \(d\). Its cumulative mass at \(\log z\) is exactly \(G(z)\).

Each remaining prime pair carries weight at most \((1/4+o(1))\log^2 X\). Hence the unwanted part of (16) has upper limiting fraction at most
\[
                    \frac{6}{4\theta^3}\delta .              \tag{21}
\]
Taking the infimum over fixed \(\theta<1/4\) after the upper limit
gives \(96\delta<0.309\), using \(\pi>3.14\).
Thus a positive fraction of the weight remains. Dividing by the maximum
weight per pair proves the lemma.

\end{proof}
\begin{proof}[Completion of the proof of Theorem~1.1]

For each pair the three prime factors of \(D\) have disjoint residue
sets modulo 24, as noted after (4). These residues determine the
signs as well. Hence the map to \(D\) is injective. Moreover
\[
 q-40UV=(U-398600V)^2+230480V^2>0.
\]
Thus \(40D<q^2\) \leanref{12}. Taking \(X=\sqrt{40Y}\) in the lemma
proves (2).
\end{proof}

\section*{An example}
Take \(U=4410139\) and \(V=8419331\). Then
\[
 q=11262355840986928502924161,\qquad
 D=418176002531612163503153422925373834449.
\]
Here is a short certificate for the prime conditions. Trial division
suffices for \(U,V\) and \(r=288065568998593\).
We have \(q-1=39096501120r\), \(r^2>q\), and repeated squaring gives
\[
 2^{q-1}\equiv1\bmod q,\qquad
 \gcd(2^{39096501120}-1,q)=1 .
\]
Thus every prime divisor of \(q\) is \(1\bmod r\), proving primality.
The two residues of \(U,V\) modulo \(400920\) are \(19,11\), so the
argument of Sections~3--6 applies directly \leanref{14}.

\appendix
\section{The two linear coordinates of the ellipse}\label{app:ellipse}

We give a proof of (16) for the specific lattice used here. This is a
case of the statement of \cite[Theorem A]{AW}. The reason for including
the details is a range issue in the argument for Type I in v1.
For \(N=\sqrt X\), level \(L\) (denoted by \(D\) in that argument) and \(H=\lfloor N/L\rfloor\), a
convolution of three progression measures of length \(2H+1\) has
squared \(\ell^2\)-norm at least \((2H+1)^{-3}\), by Cauchy's inequality
on its support \leanref{13}. At \(L=X^{2/5}\) this precludes the bound
\(O(X^{-1/2})\) in \cite[Lemma 7.3]{AW}, even on average. This concerns the printed estimate only.
For two forms we can use the single difference argument of
\cite[Section 6]{GS}. We give the details for both types of sums and
the main term to specify the external inputs. We use the general sieve,
uniformity, concatenation and prime ideal results in \cite{GS}.

\subsection{The lattice and the comparison}
In this appendix \(K=\Q(\sqrt{-195})\), \(\mathcal O=\mathcal O_K\),
\(\lambda=-398580+288\sqrt{-195}\), and
\(\Lambda_0=\mathbf Z+\mathbf Z\lambda\) has index \(I=576\) in
\(\mathcal O\). The coordinates \(u(z),v(z)\) in \(z=u+v\lambda\)
are signed rational numbers here. The required coset is
\[
 \Gamma=19+11\lambda+M\Lambda_0,\qquad M=400920.
\]
Its index as a translate is \(J=IM^2\), and \(\rho=2\pi/(J\sqrt{195})\).
The only units are \(\pm1\), and at most one generator of any principal
ideal is in \(\Gamma\).

Write \(R=\lceil cN\rceil\) with a fixed \(c\) large enough that both
coordinates have absolute value at most \(R\) for \(\mathrm N z\le X\).
Let \(P(n)=\log|n|\) for \(|n|\) prime and zero otherwise, and set
\[
 Z=\exp((\log R)^{1/10}),\quad C_Z=\prod_{l\le Z}(1-1/l)^{-1},
 \qquad W(n)=C_Z\mathbf1_{(n,\prod_{l\le Z}l)=1},
\]
with products over primes. It suffices to prove
\begin{equation}\label{eq:prime-ellipse}
 \sum_{\substack{z\in\Gamma,\ \mathrm N z\le X\\ \mathrm N z\ {\rm prime}}}
 P(u(z))P(v(z))\log\mathrm N z
 =(\rho\mathfrak S+o(1))X .
\end{equation}
Partial summation removes the logarithm, and the prime powers cost
\(O(X^{3/4}\log^3 X)\) without it. We compare \(PP\) with \(WW\)
one coordinate at a time.

For each difference take functions \(f,g\) on \(\mathbf Z\) in the
coordinates \(Iu,Iv\), in either order, with \(f\) the difference
factor. At \(In\) put the relevant weight
\(P-W\), \(P\) or \(W\), divided by \(2\log X\), restricted to
\(|n|\le R\) and the prescribed class \(19\) or \(11\bmod M\).
Put zero elsewhere. These functions are 1-bounded for large \(X\). For every fixed
\(j\ge2\) and \(A_0>0\) we have
\begin{equation}\label{eq:uniform}
 \|f\|_{U^j[N]}\ll_{j,A_0}(\log X)^{-A_0}.
\end{equation}
Indeed \cite[Proposition 4.4]{GS} with scale \(R^2\) gives this on
the positive half. Use reflection and the triangle inequality for
the negative half. A fixed residue restriction is a linear combination
of linear phases, which preserve \(U^j\). Dilation with zero extension
preserves the unnormalized cube sum since every contributing vertex
is a multiple of \(I\). Throughout, normalized \(U^j[N]\) is the norm
on \(\mathbf Z\) divided by that of \(\mathbf1_{[N]}\), whose
\(2^j\)-th power is \(\asymp_j N^{j+1}\). Fixed changes of scale
are harmless.

For an integral ideal \(\mathfrak a\) of norm at most \(X\) put
\[
 w(\mathfrak a)=\frac{\log\mathrm N\mathfrak a}{\log X}
      \sum_{(z)=\mathfrak a} f(Iu(z))g(Iv(z))
\]
with coordinates interchanged if needed. Extend by zero beyond \(X\).
We may set \(w(\mathcal O)=1\) to normalize the supremum in
\cite[Lemma 3.2]{GS}. This contributes at most 1 to Type I and
nothing to the prime or semiprime sums.

\subsection{Type I and Type II}
Fix \(B_0>1\), put \(\delta=(\log X)^{-B_0}\), and take \(C_0\)
sufficiently large in terms of \(B_0\). We prove cancellation
\(O(\delta X)\) for the sums
\[
 \sum_{\mathrm N\mathfrak a\asymp L}
  \sum_{\mathfrak b} A_{\mathfrak a} B_{\mathfrak b}
  w(\mathfrak a\mathfrak b).
\]
In Type I we take \(L\le N(\log X)^{-C_0}\), \(|A|\le1\),
\(B=1\). In Type II we take
\((\log X)^{C_0}\le L\le X^{3/8}\), \(|A|,|B|\le1\).
The dyadic ranges can be taken as in \cite[Definition 3.1]{GS}.
Write \(\gg\delta^{O(1)}\) for a lower bound by a fixed positive
power times a constant. The powers below are independent of \(C_0\).

Fix the class of \(\mathfrak a\) and an integral ideal \(\mathfrak i\)
of inverse class. Only the inverse class of \(\mathfrak a\) contributes
for \(\mathfrak b\). Write
\[
 (\alpha)=\mathfrak a\mathfrak i,\qquad
 (\beta)=\mathfrak b\mathfrak i^{-1}.
\]
Then \(\alpha\in\mathfrak i,\ \beta\in\mathfrak i^{-1}\).
Use fixed integral bases for these two lattices. The coordinates
\(a,z\in\mathbf Z^2\) satisfy
\[
 |a|\asymp\sqrt L,\qquad |z|\ll T=N/\sqrt L,\qquad
 Iu(\alpha\beta)=r(a)z,\quad Iv(\alpha\beta)=s(a)z.
\]
Here \(r,s\) are fixed invertible linear maps to integral rows.
Indeed multiplication in a field followed by any nonzero rational
linear functional gives a nondegenerate pairing, and
\(\mathfrak i\mathfrak i^{-1}=\mathcal O\).
The determinant of these two rows is a fixed nonzero rational multiple
of \(\mathrm N\alpha\). Summing over both signs of each generator
counts each product generator twice, so divide by two. All fixed
congruences remain inside \(f,g\).

Suppose that a sum exceeds \(\delta X\) in absolute value. Integrating
the cutoff \(\mathbf1_{t\le\mathrm N(\mathfrak a\mathfrak b)\le X}\)
against \(dt/(t\log X)\) for \(1\le t\le X\) removes the logarithm.
Fix a cutoff and class retaining a constant fraction of the lower
bound. In Type I take absolute values of the inner sums. In Type II
apply Cauchy--Schwarz in \(z\) to remove \(B\), and expand the square.
There are \(O(T^2)\) possible \(z\) and \(O(L)\) possible \(a\).
Consequently on \(\gg\delta^{O(1)}L\) indices \(a\), respectively
\(\gg\delta^{O(1)}L^2\) pairs \(a,a'\), we have a sum of size
\(\gg\delta^{O(1)}T^2\) in \(z\). Its factors are
\[
 f(r(a)z)g(s(a)z)
 \quad\text{or}\quad
 f(r(a)z)g(s(a)z)\overline{f(r(a')z)g(s(a')z)} .
\]
The domain is an elliptic annulus, possibly an intersection of two
such annuli. It may be replaced by one rectangle at a further power
loss. Indeed a grid of mesh \(\epsilon T\) misses
\(O(\epsilon T^2+T)\) lattice points at the boundary and uses
\(O(\epsilon^{-2})\) boxes. Take \(\epsilon\) a sufficiently small
quantity \(\delta^{C_1}\) with \(C_1\) large. The omitted point \(z=0\) contributes
zero.

Discard \(a\) for which the gcd of the row \(r(a)\) exceeds a sufficiently
large fixed power of \(\delta^{-1}\). There are \(O(L/D_0)\) with gcd
above \(D_0\), by summing \(O(L/d^2)\) over \(D_0<d\ll\sqrt L\).
In Type II also discard pairs for which some other row is parallel
to \(r(a)\). For each \(a\), either of the two rows at \(a'\) gives
\(O(\sqrt L)\) exceptions, negligible by the lower bound on \(L\).
Denote the remaining set of indices by \(\mathcal Q\).

\subsection{Differencing along the other rows}
At each index take \(r=r(a)\), and let \(b_j\) run over the other
rows, with \(j\) from 1 to \(s_0=1\) or 3. Put
\(v_j=(b_{j,2},-b_{j,1})^{\mathsf t}\), \(t_j=rv_j\ne0\) and
\(H=\lfloor N/L\rfloor\). Write
\(\Delta_h f(x)=f(x)\overline{f(x+h)}\). For each index we claim
\begin{equation}\label{eq:diff}
 \mathop{\mathbf E}_{h,h'\in[-H,H]^{s_0}}
 \|\Delta_{t_1(h_1-h'_1)}\cdots
   \Delta_{t_{s_0}(h_{s_0}-h'_{s_0})} f\|_{U^2[N]}^4
 \gg\delta^{O(1)}.
\end{equation}

To remove the \(j\)-th factor, translate the entire summand, including
its rectangle, by \(h_jv_j\) and average. The factor in that row is
unchanged, including all its previous differences. Apply
Cauchy--Schwarz in \(z\) to remove it. The translated supports contain
in total \(O(T^2)\) possible \(z\), since \(H|v_j|\ll T\).
Expanding and translating back gives the next difference with an
independent \(h'_j\), on an intersection of translated rectangles.
Thus a lower bound \(\eta T^2\) gives an average of absolute values
at least \(c_1\eta^2 T^2\). Iterate using Cauchy's inequality in the
earlier shifts. For a proportion \(\gg\delta^{O(1)}\) of all shifts
the remaining function \(F\) of \(rz\) has sum of absolute value
\(\gg\delta^{O(1)}T^2\) on some rectangle. Here the absolute value
is taken after summation.

For clarity we give the projection step even when one coefficient
of \(r\) vanishes. In a box of side \(O(T)\) the multiplicity of
\(rz\) is at most \(O(1+T\gcd(r)/|r|)\ll\delta^{-O(1)}T^2/N\),
by the primitive kernel vector. Here \(T^2/N=N/L\ge1\).
Average the rectangle sum over
translations by a symmetric square of side \(\eta' T\), with
\(\eta'\) sufficiently small in terms of the last lower bound.
The boundary error is \(O(\eta'T^2+T)\).
The pushforward \(\mu\) of the uniform translation measure under \(r\)
satisfies \(\|\mu\|_2^2\le\|\mu\|_\infty\ll\delta^{-O(1)}/N\).
Cauchy--Schwarz and the same multiplicity bound give
\[
 \sum_x |\mathbf E_{t\sim\mu} F(x+t)|^2\gg\delta^{O(1)}N.
\]
Expanding and applying Cauchy--Schwarz in the difference of the shifts,
using \(\|\mu*\mu\|_2\le\|\mu\|_2\), gives
\(\|F\|_{U^2[N]}^4\gg\delta^{O(1)}\). This proves \eqref{eq:diff}.

\subsection{Averaging the steps}
We record the multiplicities used in both ranges. For a nonzero
integer \(t\), the number of \(a\) giving
\(\det(r(a),s(a))=t\) is \(O(\tau(|t|))\), since this fixes the norm
of \(\alpha\). Indeed the number of ideals of a given norm \(m\)
is at most \(\tau(m)\) by splitting into prime powers, and the fixed
rational scale costs a bounded factor.
Each mixed determinant is a nondegenerate integral bilinear form in
\(a,a'\). Its multiplicity at \(t\ne0\) is \(O(L\tau(|t|))\).
To see this write \(a=d a_0\) with \(a_0\) primitive, so \(d\mid t\).
The row acting on \(a'\) after division by \(d\) has size
\(\asymp |a_0|\) and gcd dividing the fixed determinant of its matrix,
by the adjugate. This leaves \(O(1+\sqrt L/|a_0|)\) choices for \(a'\).
Summing over \(0<|a_0|\ll\sqrt L/d\) and over \(d\) gives the claim.

For a uniform index in \(\mathcal Q\) and independent uniform
\(h,h'\in[-H,H]\), each step \(t_j(h-h')\) therefore has mass
\(1/(2H+1)\) at zero. At \(0<|b|\ll N\) its mass is at most
\[
 \frac{\delta^{-O(1)}}{LH}\sum_{t\mid |b|}\tau(t)
 \ll \frac{\delta^{-O(1)}}{N}\tau(|b|)^2 .
\]
This uses the full set of retained indices, including the free
\(a'\) in the unmixed case. The squared \(\ell^2\)-norm of the
nonzero part is \(\ll\delta^{-O(1)}(\log X)^{15}/N\), since
\(\tau^4\le\tau_{16}\) and the elementary divisor sum bound applies.

In Type I, the zero step contributes \(O(H^{-1})\) in
\eqref{eq:diff}, negligible for \(C_0\) large. Average the rest over
\(\mathcal Q\) and apply Cauchy--Schwarz in the step
\leanref{13}. The normalized \(U^2\)-norms of these bounded differences
are \(O(1)\), so the fourth power on the left of \eqref{eq:diff}
can first be bounded by a constant times the square. We obtain
\[
 \frac1N\sum_b\|\Delta_b f\|_{U^2[N]}^4
 \gg\delta^{O(1)}(\log X)^{-15}.
\]
The left side is comparable to \(\|f\|_{U^3[N]}^8\), contrary
to \eqref{eq:uniform}.

In Type II put \(\mu_{j,i}\) equal to the uniform measure on
\(t_j(i)[-H,H]\) for \(i\in\mathcal Q\).
For four independent indices \(i_1,\dots,i_4\),
\begin{equation}\label{eq:fourenergy}
 \mathbf E\|\mu_{j,i_1}*\cdots*\mu_{j,i_4}\|_2^2
 \ll H^{-4}+\delta^{-O(1)}(\log X)^{15}/N .
\end{equation}
Indeed the left side is the probability that four independent
steps of the preceding law sum to zero. Either all are zero or at least
two are nonzero. For each pair of nonzero steps fix the others and use
Cauchy--Schwarz on their nonzero parts. Here \(H^4\gg N\)
because \(L\le X^{3/8}\).

We spell out the use of concatenation. For a list of symmetric
measures the Gowers--Peluse norm to the power \(2^k\), where \(k\)
is the list length, is the sum over \(x\), divided by the scale,
of the expected \(k\)-fold difference in independent shifts, each
shift being the difference of two samples from its measure.
This is the translated form of \cite[Section 5]{GS}.
Choose \(S\) a fixed integer multiple of \(N\) rounded up
large enough that \([-S,S]\) contains the support of \(f\), the
ordinary shifts occurring below, all progression supports and all
their fourfold sums. Write \(\Omega_i=(\mu_{1,i},\mu_{2,i},\mu_{3,i})\)
and \(b_j=t_j(i)(h_j-h'_j)\). Commuting the five differences gives
\[
\begin{aligned}
 &\mathbf E_{i,h,h'}\|\Delta_{b_1}\Delta_{b_2}\Delta_{b_3} f\|_{U^2[N]}^4\\
 &\quad=\frac{S}{\|\mathbf1_{[N]}\|_{U^2(\mathbf Z)}^4}
 \sum_{y,y'}\mathbf E_i
 \|\Delta_y\Delta_{y'}f\|_{U_{\rm GP}[S;\Omega_i]}^8 .
\end{aligned}
\]
Indeed the ordinary cube sum runs over \(x,y,y'\), whereas the
three-measure average divides the sum over \(x\) by \(S\).
The multiplier is \(\asymp N^{-2}\). Only \(O(N^2)\) shift pairs
contribute and the summands are nonnegative and bounded. Thus
\eqref{eq:diff} gives \(\gg\delta^{O(1)}N^2\) pairs for which
the mean over \(i\) is \(\gg\delta^{O(1)}\).
For each such pair use \cite[Lemma 5.5]{GS} with \(s=3,m=4\).
It gives a fixed number \(t\) of independent indices and the
same kind of lower bound for the mean \(2^k\)-th power with
\(k=3\binom{t}{4}\) measures, \emph{all} the fourfold convolutions
for the three rows. Write \(\eta\gg\delta^{O(1)}\) for the resulting lower bound
on the mean, \(C_*\) for an upper bound on each norm power and
\(B_*\) for the upper bound in \eqref{eq:fourenergy}.
Discard tuples with any squared measure norm above
\(2kC_*B_*/\eta\). By Markov's inequality and the union bound
their total contribution is at most \(\eta/2\).
Some remaining tuple therefore gives at least \(\eta/2\), with
all squared norms \(\ll(\log X)^{O(1)}/S\).
Corollary 5.3 of \cite{GS} now gives
\[
 \|\Delta_y\Delta_{y'} f\|_{U^{2k}[N]}\gg(\log X)^{-O(1)}.
\]
Summing the \(2^{2k}\)-th powers over the retained pairs and using
nonnegativity on all other pairs contradicts \eqref{eq:uniform}
with \(j=2k+2\). This proves the required Type I and II bounds.

\subsection{Removing the semiprimes}
By \cite[Lemma 3.2]{GS}, taking its saving exponent \(A_0=6\)
and \(B_0=2A_0+4\), it remains to bound
\[
 \sum_{\substack{\mathrm N(\mathfrak p\mathfrak q)\le X\\
   \min(\mathrm N\mathfrak p,\mathrm N\mathfrak q)\ge
   N\exp(-(\log\log X)^2)}} |w(\mathfrak p\mathfrak q)|
 =o(X/(\log X)^3).
\]
Take \(p=\mathrm N\mathfrak p\le N\) for the smaller factor and
\(Y=\sqrt{X/p}\). Use the two ideal bases above with
\(\mathfrak a=\mathfrak p\). The coordinates of \(\beta\) are
\(O(Y)\). The form \(Q_0(\beta)=\mathrm N\mathfrak i\cdot\mathrm N\beta\)
is an integral binary quadratic form, since \((\beta)\mathfrak i\)
is integral. Its value is
\(\mathrm N\mathfrak q\) here. The two integer linear forms are
\(Iu(\alpha\beta),Iv(\alpha\beta)\). For primes \(l\) outside a
fixed set and not dividing \(p\), multiplication by \(\alpha\)
is invertible between the two lattices modulo \(l\), since its image
\(\mathfrak p\) has index \(p\) in \(\mathcal O\). Thus when sieving
\(Q_0\) and any \(j\) of the linear forms, the excluded proportion is
\[
 \beta_l=(1+\xi(l)+j)/l+O(l^{-2}).
\]
Indeed the norm and the axes are the same configuration of lines
as in (15). All small exceptional primes may be omitted. No prime
dividing \(p\) is below \(Z'=X^{1/500}\) for large \(X\), including
when \(p\) is the square of an inert prime.

Before restoring the normalization, majorize each coordinate by
\(P+W\). Values with a prime coordinate of absolute value at most
\(Z'\) cost \(O(Z'N\log^2 X)\) in total, by counting the original
integer coordinates and using unique ideal factorization. For each
term use cutoff \(Z_i=Z'\) for \(P\), \(Z_i=Z\) for \(W\), and
sieve \(Q_0\) to \(Z'\). The count in the box is
\[
 \ll Y^2\prod_{l\le Z'}(1-\beta_l)
 \ll \frac{Y^2}{\log Z'\log Z_1\log Z_2},
\]
where \(j\) at \(l\) counts the coordinate cutoffs still in force.
The last bound uses Mertens' theorem and convergence of
\(\sum_l\xi(l)/l\) in prime order.

For the first bound use the square in (19) with divisor limit
\(R_0=(Z')^{12}\) and local densities \(\beta_l\), omitting zero
densities. The denominator is at least half the complete product
\(\prod(1-\beta_l)^{-1}\). In fact, under the product weights
proportional to \(\prod_{l\mid d}\beta_l/(1-\beta_l)\), the mean of
\(\log d\) is \(\sum\beta_l\log l\le(4+o(1))\log Z'\).
Apply Markov's inequality. The lattice errors contribute at most
\(X^{o(1)}R_0^2(Y+R_0^2)\) as in (18), which after division by \(Y^2\) is at most
\[
 X^{o(1)}\big(X^{24/500-1/4}+X^{48/500-1/2}\big)
\]
since \(Y\ge X^{1/4}\). Summing the absolute errors over the
smaller prime ideals costs at most \(X^{0.798+o(1)}\), using
\(Y\le X^{1/4+o(1)}\). Restoring the weights costs
\(O(\log Z_1\log Z_2)\). Thus the unnormalized contribution is
\[
 \ll \frac X{\log X}
 \sum_{N\exp(-(\log\log X)^2)\le\mathrm N\mathfrak p\le N}
        \frac1{\mathrm N\mathfrak p}
 \ll X(\log\log X)^2/(\log X)^2 ,
\]
apart from the small coordinates just removed. The last estimate
follows by dyadic summation and the prime ideal upper bound.
Ordered pairs cost at most a factor of two. Dividing by
\((2\log X)^2\) gives \(O(X(\log\log X)^2/\log^4 X)\),
including the small coordinates. To recover \eqref{eq:prime-ellipse}
we multiply by \(4\log^3 X\), restoring the two coordinate weights
and the norm logarithm. Both this error and the sieve remainder
\(O(X/\log^6 X)\) then give \(o(X)\). Prime ideals of residue
degree two contribute \(O(N\log^3 X)\) to the unnormalized prime
sum. This justifies replacement of both \(P\)'s by \(W\) in
\eqref{eq:prime-ellipse}, with error \(o(X)\).

\subsection{The comparison main term}
Here are details of the ray class calculation, following
\cite[Section 8]{GS} and \cite[Section 5]{AW}.
Put \(m_0=IM\), so \(m_0\mathcal O\subset M\Lambda_0\),
and \(m_0\) has the same prime support as \(M\). The coset occupies
\(m_0^2/J\) unit residues modulo \(m_0\mathcal O\), by (5).
For \(l\nmid m_0\), among the
\((l-1)(l-\xi(l))\) unit residues modulo \(l\mathcal O\), exactly
\(2(l-1)\) have \(l\mid uv\), in the coordinates \(u,v\) reduced
modulo \(l\). Set
\[
 b_l=2/(l-\xi(l)),\qquad b(d)=\prod_{l\mid d}b_l .
\]
Restrict to \(\mathrm N z>Z\), at negligible cost, and apply the two
Bonferroni bounds to the primes \(l\le Z,\ l\nmid m_0\) dividing
\(uv\). Truncate at the consecutive orders
\(\lfloor100\log\log X\rfloor\) and its successor. For every squarefree
\(d\) in these truncations use the ray group modulo
\(m_0d\mathcal O\). The selected residues represent distinct ray
classes, since the only other generator has the wrong sign modulo
\(M\). The group has order \(h_K\varphi_K(m_0d\mathcal O)/2\),
where \(\varphi_K\) counts units. Thus the fraction selected is
\[
 a(d)=\frac{2}{h_KJ}
 \prod_{l\mid m_0}\big[(1-1/l)(1-\xi(l)/l)\big]^{-1} b(d).
\]

Expand the indicator of these classes in ray characters. Its principal
coefficient is \(a(d)\) and every coefficient has absolute value at
most \(a(d)\). Apply \cite[Proposition 8.3]{GS} at frequency zero.
The main term is \(Xa(d)\). The norms of all moduli, the number of
terms and the numbers of characters are each at most
\(\exp(O((\log X)^{1/10}\log\log X))\). Hence the ordinary errors
\(O(X\exp(-c_2\sqrt{\log X}))\) sum to \(o(X)\) even after multiplying
by \(C_Z^2\). Removing prime ideal powers, degree-two primes and
norms at most \(Z\) here costs \(X^{1/2+o(1)}\) altogether.

For the possible exceptional primitive character of conductor
\(\mathfrak f\) and zero \(\beta_0\), if
\(\mathrm N\mathfrak f\le(\log X)^{20}\), use
\(1-\beta_0\gg(\mathrm N\mathfrak f)^{-1/40}\) and
\(\sum_d b(d)\le\prod_{l\le Z,\,l\nmid m_0}(1+b_l)\ll(\log Z)^2\).
Otherwise a contribution requires \(\mathfrak f\mid m_0d\mathcal O\),
so \(d\) must be divisible by the product \(d_0\) of rational primes
below \(\mathfrak f\) outside \(m_0\). In that case
\(\mathrm N\mathfrak f\le(m_0d_0)^2\).
The sum of coefficients is \(O(b(d_0)(\log Z)^2)\), and
\(b(d_0)\ll d_0^{-1/2}\). Either way the contribution, including
\(C_Z^2\), is \(o(X)\). The small conductor estimate is ineffective.

The tails of the main term are negligible since
\(\sum_{l\le Z,\,l\nmid m_0}b_l\le(2+o(1))\log\log Z\);
the order \(j\) sum is bounded by the \(j\)-th power of this quantity
divided by \(j!\), giving \(o(C_Z^{-2})\) after summing the tail. By the class number formula \(2/(h_KJ)=\rho/L(1,\xi)\).
Consequently the resulting product
\[
 a(1) C_Z^2\prod_{\substack{l\le Z\\ l\nmid m_0}}(1-b_l)
 \longrightarrow \rho\mathfrak S .
\]
Indeed away from \(m_0\) one uses
\((1-\xi(l)/l)(1-b_l)=1-(2+\xi(l))/l\) and (15).
At primes of \(m_0\) the factor is \((1-1/l)^{-3}\).
This proves \eqref{eq:prime-ellipse} and hence (16).

\section*{AI assistance}
OpenAI Codex was used extensively in developing the arguments, comparing
the literature, writing the manuscript and checking the calculations.
Codex also produced the Lean companion. Its scope is specified in the declaration index.
No end-to-end formal verification of Theorem~1.1 is claimed.

\clearpage
\section*{Guide to the Lean companion}\label{sec:lean}
\noindent
The \leanlink{} uses Lean and mathlib v4.36.0. Its entry point is
\code{VisibilityTwins.lean}. Run \code{lake build} and
\code{lake env lean Audit.lean} in the companion directory.
Names are relative to \code{VisibilityTwins}. File names omit
\code{.lean}. Click a number below to return to the corresponding text.
The companion README links to the source lines.
The main entry \code{per_parameter} takes just the two progressions,
the sign and norm equations, and the three primality assumptions.
It returns \code{Consequences}, including both rational point counts.

\newcommand{\entry}[3]{\par\smallskip\noindent
  \hypertarget{lean.#1}{\hyperlink{claim.#1}{\textsf{\textbf{#1}}}}\quad\textit{#2.} #3\par}
\begingroup\small\raggedright
\entry{1}{Models and prime conditions}
{Curves, \code{model_discs}, \code{j_identities}. Primes,
\code{Input.q_residues}, \code{Input.D_residues}, \code{Input.inert_u},
\code{Input.inert_v}, \code{Input.at257}, \code{Input.UV_square}. The discriminants
are those of the displayed models, before minimization.}
\entry{2}{Both choices of the square root}
{Periods, \code{Periods.gamma_nonsquare}. Primes,
\code{Input.split_obstruction}. These verify (7) and the obstruction at \(q\).}
\entry{3}{Two local image tests}
{Kummer, \code{Kummer.cover_iff}, \code{Input.local_images_iff}.
Descent, \code{Input.descent_iff}. DualDescent, \code{Input.dual_images_iff}.
The tests concern actual \(x\)-classes including both exceptional points.}
\entry{4}{Rational points}
{Rank, \code{Input.rational_points_finite}. RationalPoints,
\code{Input.rational_card}. The Lean proof uses halving, heights
and growth of the translated 2-adic coordinate under doubling.}
\entry{5}{Three-torsion}
{Transfer, \code{Hessian.threeEquiv}. Galois, \code{Hessian.equivariant}.
The additive bijection commutes with every field automorphism fixing \(D\).}
\entry{6}{Stable lines}
{Lines, \code{Lines.tests}, \code{Lines.no_line}. A point killed by 3
whose conjugates equal itself up to sign is zero.}
\entry{7}{The auxiliary group}
{Witness, \code{Input.coordinates}, \code{Input.witness_infinite}.
Comparison, \code{Input.aux_not_three_divisible}. The last statement
proves existence of a class modulo 3 without specifying its generator.}
\entry{8}{Vanishing over \(\Q_3\)}
{AtThree, \code{Input.no_three_torsion}. Galois,
\code{Input.aux_no_three_torsion}.}
\entry{9}{Conditional transfer}
{Comparison, \code{Comparison.bound}, \code{Comparison.transfer}.
The inputs include a common condition away from 3, a local dimension
bound, parity, Kummer maps with exactness conditions and a dual composite.
The conclusion is a pair of compatible injections of \(\F_3^2\).}
\entry{10}{Allowed residue classes}
{Densities, \code{Densities.count}, \code{Densities.count_bad}.}
\entry{11}{Finite Selberg square}
{Sieve, \code{Sieve.main_term}, \code{Sieve.upper}.
Weight equations and the residual matrix are explicit inputs.}
\entry{12}{Parameters}
{Parameters, \code{Input.ofPrimePair}, \code{Input.parameter_bound},
\code{Input.D_injective}, \code{Input.count}. No asymptotic hypothesis is used.}
\entry{13}{Two finite inequalities}
{Energy, \code{Energy.triple}, \code{Energy.step_energy}.
The support bound and weighted Cauchy inequality only.}
\entry{14}{The numerical example}
{Example, \code{Example.example_descent}, including primality by
Lucas certificates. The entry file gives \code{Example.arithmetic}.}
\endgroup

\smallskip\noindent
The companion leaves to the text the interpretation by isogeny descent,
the reduction and period comparisons, the cohomology and parity inputs,
and the analytic estimates establishing infinitude. It does not
construct the Tate--Shafarevich groups.


\begin{thebibliography}{99}
\raggedright
\bibitem{AW} N. Achenjang and K. Woo,
\emph{Prime values of linear forms and a quadratic form: one proof and two arithmetic applications},
\paper{2611.16062v1}.
\bibitem{BKLOS} M. Bhargava, Z. Klagsbrun, R. J. Lemke Oliver and A. Shnidman,
\emph{Elements of given order in Tate--Shafarevich groups of abelian varieties in quadratic twist families},
\paper{1904.00116}.
\bibitem{BGT} N. H. Bingham, C. M. Goldie and J. L. Teugels,
\emph{Regular Variation}, Cambridge University Press, 1987.
\bibitem{Cassels} J. W. S. Cassels,
\emph{Arithmetic on curves of genus 1. VIII. On conjectures of Birch and Swinnerton-Dyer},
J. Reine Angew. Math. 217 (1965), 180--199.
\bibitem{DD} T. Dokchitser and V. Dokchitser,
\emph{On the Birch--Swinnerton-Dyer quotients modulo squares},
\paper{math/0610290v3}.
\bibitem{GS} B. Green and M. Sawhney,
\emph{Primes of the form \(p^2+nq^2\)}, \paper{2410.04189v3}.
\bibitem{PS} B. Poonen and M. Stoll,
\emph{The Cassels--Tate pairing on polarized abelian varieties},
Ann. of Math. 150 (1999), 1109--1149.
\bibitem{Rohrlich} D. E. Rohrlich,
\emph{Galois theory, elliptic curves, and root numbers},
Compositio Math. 100 (1996), 311--349.
\bibitem{Twins} A. Shiga,
\emph{Infinitely many pairs of non-isomorphic elliptic curves sharing the same BSD invariants},
\paper{2507.18574v3}.
\bibitem{Shiga} A. Shiga,
\emph{Nontrivial torsion in the Tate--Shafarevich group of elliptic curves via visibility and twists},
\paper{2602.19861v3}.
\bibitem{Sil} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves},
second edition, Graduate Texts in Mathematics 106, Springer, 2009.
\bibitem{Tate} J. Tate, \emph{Duality theorems in Galois cohomology
over number fields}, Proc. ICM Stockholm (1962), 234--241.
\end{thebibliography}
\end{document}